\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Deterministic polynomial-time vanishing for Schubert structure constants},pdfauthor={Oliver Pechenik},pdfsubject={Mathematical proof developed by GPT-6.3 Astra; exposition drafted by GPT-6.1 Sol}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Fl}{\mathrm{Fl}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\frn}{\mathfrak n}
\newcommand{\frb}{\mathfrak b}
\newcommand{\Sch}{\mathfrak S}
\newcommand{\HH}{\mathcal H}
\newcommand{\TT}{\mathcal T}
\newcommand{\Apencil}{\mathcal A}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Span}{span}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Deterministic Schubert vanishing]{Deterministic polynomial-time vanishing for \\Schubert structure constants}

\date{15 December 2026}
\begin{document}
\begin{abstract}
We give a deterministic algorithm deciding whether an ordinary type A complete-flag Schubert structure constant vanishes. The input consists of three permutations in one-line notation, and the running time is polynomial in the bit length of this input. We first express the coefficient as the rank of the coefficient matrix of a determinant with two independent triangular actions. We then encode its vanishing by the existence of a generic nonzero map between diagrams of filtered spaces. An exact rank-improvement procedure decides this existence question. Its progress is measured by the equation rank and the ranks of southwest submatrices of a kernel vector.
\end{abstract}
\maketitle
\begin{center}\small \it Communicated by Oliver Pechenik\end{center}

\section{Introduction}
Let $\Fl_n$ be the variety of complete flags in $\C^n$. Its integral cohomology has the Schubert basis $\{\sigma_w:w\in S_n\}$. We consider the nonnegative integers defined by
\[
 \sigma_u\sigma_v=\sum_{w\in S_n}c^w_{u,v}\sigma_w.
\]
We prove the following result for these ordinary structure constants.

\begin{theorem}\label{thm:main}
Given $u,v,w\in S_n$ in one-line notation, whether $c^w_{u,v}=0$ can be decided in deterministic polynomial bit time.
\end{theorem}

For type A Grassmannians, the corresponding question concerns Littlewood--Richardson coefficients. The saturation theorem of Knutson and Tao \cite{KT} makes rational feasibility of the hive inequalities sufficient for positivity with integral boundary data: a rational feasible point yields an integral point after dilation, and saturation removes the dilation. Polynomial-time feasibility methods therefore decide positivity. De Loera and McAllister \cite{DM} give an ellipsoid-based algorithm, while Mulmuley, Narayanan, and Sohoni \cite{MNS} establish a strongly polynomial arithmetic bound together with polynomial bounds on operand bit lengths. The Grassmannian statement allows partitions given in binary. Our input convention is instead explicit permutations; these complexity statements should be distinguished.

For complete flags, Knutson's 
\cite[Lemma~1.1]{KnuDescent} gives a sufficient condition for vanishing:
$c^w_{u,v}=0$ if $w$ has a right descent that is absent from both $u$ and
$v$; see also \cite[Corollary~4.15]{PWInverse} for another proof.
St.~Dizier and Yong \cite[Theorems~A and~B]{SDY} give a polynomial-time
tableau test that certifies further vanishing cases. 

Purbhoo's criterion \cite[Corollary 2.5 of the arXiv version]{Purbhoo} expresses nonvanishing through generic translates of conormal spaces. Pak and Robichaux developed polynomial-size algebraic formulations and a parametric Hilbert Nullstellensatz approach. Their preprint \cite[Theorem 1.4 and Lemma 1.9]{PR24} originally obtained the inclusion of Schubert vanishing in $\mathsf{coAM}$ assuming GRH: nonvanishing reduces to parametric polynomial-system solvability, which lies in $\mathsf{AM}$ under that assumption. Version 2 covers all classical types. Their effective Nullstellensatz paper \cite[Theorem 1.1 and Lemma 1.4]{PReff} originally established the inclusion in $\mathsf{AM}\cap\mathsf{coAM}$ under GRH, by reducing both vanishing and nonvanishing to parametric solvability.

In November 2026, Alp\"oge and Claude announced a Lean proof of GRH for Dirichlet $L$-functions \cite{AC}; this scope does not supply the Dedekind-zeta hypothesis needed for effective Chebotarev in Koiran's argument. In December 2026, OpenAI released a Lean proof of the extended Riemann hypothesis for Dedekind zeta functions of every number field \cite{OAIERH}, with independent kernel-replay checks reported by Sutherland \cite{Sutherland}. The latter supplies the effective Chebotarev input, so the originally conditional Pak--Robichaux inclusions just described are now unconditional. Their later $\mathsf{coRP}$ test is independent of these proofs, and removing the number-theoretic hypothesis does not derandomize either algorithm.

There are also unconditional results. Pak and Robichaux \cite[Theorem B.3]{PR24} put Schubert vanishing in $\mathsf P_{\mathbb R}$ in the real Blum--Shub--Smale model, in all classical types. This model counts exact real arithmetic operations and does not itself bound integer bit lengths. Their later paper \cite[Theorem 1.1 and \S4.4]{PRrand} gives an unconditional polynomial bit-time randomized determinant identity test in all classical types. A vanishing coefficient is always reported as zero; a positive coefficient is reported as positive with arbitrarily prescribed bounded error. Thus vanishing belongs to $\mathsf{coRP}$. The deterministic bit-complexity question remains beyond these results; we resolve it in type A.

Our proof has two reductions. First, we separate the left and right triangular actions in the conormal determinant. The coefficient matrix of the resulting biform has rank exactly $c^w_{u,v}$, so in particular this determinant vanishes identically if and only if the structure constant vanishes. Second, we realize the generic kernel of this determinant as the space of maps between two explicitly constructed diagrams of filtered spaces. The entries of all arrows in these diagrams are independent parameters. This independence permits a tangent-space stopping test. When the test fails, either the equation rank increases or a bounded sum of submatrix ranks increases. A finite integer grid finds the improvement, and exact elimination keeps the bit lengths polynomial.

\bigskip

\paragraph{\bf Provenance.}
GPT-6.3 Astra developed the mathematical proof. GPT-6.1 Sol drafted the exposition with fairly minor expository edits by Oliver Pechenik. Dot research separately checked the proof and ran an independent modular audit. This statement records the preparation of the note; it does not assert independent verification or derivation by the depositor, Oliver Pechenik. Oliver can't even claim credit for clever prompting, since the result exhibited here isn't even what he asked Astra to prove. The proof has not been formally verified in Lean or subjected to human referee review.

\section{A determinant with independent triangular actions}\label{sec:det}
We use column flags in this section. Let $B\subset\GL_n(\C)$ be upper triangular, and identify $\Fl_n=\GL_n(\C)/B$. The class $\sigma_a$ has codimension $\ell(a)$ and is represented by the closure of $B^-aB/B$. Here $\ell(a)$ is the inversion number and permutation composition is from right to left. A mismatch $\ell(u)+\ell(v)\ne\ell(w)$ gives $c^w_{u,v}=0$ immediately. Otherwise set
\[
 N=\binom n2,\qquad w_0(i)=n+1-i,\qquad
 (t_1,t_2,t_3)=(u,v,w_0w).
\]
Schubert duality gives
\begin{equation}\label{eq:c}
 c:=c^w_{u,v}=\int_{\Fl_n}\sigma_{t_1}\sigma_{t_2}\sigma_{t_3},
 \qquad \sum_{h=1}^3\ell(t_h)=N.
\end{equation}
The case $n=1$ has $c=1$, so we may assume $n\ge2$.

Let $\frn$ be the strictly upper triangular $n\times n$ matrices and let $E_{ij}$ denote the matrix units. Define
\[
 L_h=\Span\{E_{ij}:i<j,\ t_h(i)>t_h(j)\}\subseteq\frn.
\]
For $h=1,2,3$, let $X_h$ and $Z_h$ be upper triangular matrices whose allowed entries are independent variables. Fix orders on the matrix-unit bases, and form
\begin{equation}\label{eq:split}
 \Lambda_{X,Z}:\bigoplus_{h=1}^3L_h\longrightarrow\frn,
 \qquad (D_1,D_2,D_3)\longmapsto\sum_{h=1}^3X_hD_hZ_h.
\end{equation}
This is square by \eqref{eq:c}. Its entry in row $(a,b)$ and column $(h,i,j)$ is $X_{h,ai}Z_{h,jb}$. Write
\begin{equation}\label{eq:biform}
 \Delta(X,Z)=\det\Lambda_{X,Z}
       =\sum_{\alpha,\beta}C_{\alpha\beta}X^\alpha Z^\beta.
\end{equation}
Here $C$ is the finite integer matrix indexed by the degree-$N$ monomials in the two variable sets; zero rows and columns may be retained.

\begin{proposition}\label{prop:rank}
The coefficient matrix $C$ has rank $c$ over $\Q$. Consequently, $\Delta$ is identically zero if and only if $c=0$.
\end{proposition}

The matrix $C$ is implicit and may have exponentially many rows and columns; the efficient algorithm below decides its vanishing without computing its rank when that rank is positive.

\subsection{The upper bound}
We work over $\C$, which does not change the rank of an integer matrix. Put
\[
 I_{hj}=\{i<j:t_h(i)>t_h(j)\},\qquad
 v_h(X_h)=\bigotimes_{j=1}^n\bigwedge_{i\in I_{hj}}X_he_i,
 \qquad v(X)=\bigotimes_{h=1}^3v_h(X_h),
\]
using increasing order in each wedge, and taking an empty wedge to be $1$.
For fixed $Z$, the determinant $\Delta(X,Z)$ is a linear functional on $v(X)$. Indeed, the columns in group $(h,j)$ have the form
\[
 (X_he_i)(e_j^{\mathsf T}Z_h),\qquad i\in I_{hj}.
\]
The determinant is multilinear and alternating in the first factors in each such group. These factors lie in $\Span(e_1,\ldots,e_{j-1})$, so all resulting columns remain strictly upper triangular. We may therefore factor through the indicated exterior powers before substituting the actual $X_he_i$. Reuse of a column of $X_h$ in another group causes no difficulty.

Write $\frb$ for the Lie algebra of $B$. The span of $v_h(X_h)$, for invertible upper triangular $X_h$, is the cyclic $\frb$-module generated by $v_h(I)$. Denote it by $K_{t_h}$. This is the Kra\'skiewicz--Pragacz module with this explicit wedge convention. The group-orbit span equals the Lie-algebra cyclic span: differentiation gives one inclusion, while diagonal matrices and elementary unipotent one-parameter subgroups give the other. Independence of the three matrices shows that $v(X)$ spans
\[
 M=K_{t_1}\otimes K_{t_2}\otimes K_{t_3}.
\]

Simultaneous replacement $X_h\mapsto gX_h$ for $g\in B$ multiplies the determinant by
\[
 \chi_\rho(g)=\prod_{a=1}^ng_{aa}^{n-a},\qquad
 \rho=(n-1,n-2,\ldots,0).
\]
This is the determinant of left multiplication by $g$ on $\frn$. Hence each coefficient in $Z$ gives an element of $\Hom_{\frb}(M,\C_\rho)$, where $\C_\rho$ is the one-dimensional module of weight $\rho$ with trivial strictly upper action. In particular,
\begin{equation}\label{eq:hom-bound}
 \rank C\le\dim\Hom_{\frb}(M,\C_\rho).
\end{equation}

We use two standard properties of these modules: $\operatorname{ch}K_s=\Sch_s$, and the tensor product of two such modules admits a filtration with Kra\'skiewicz--Pragacz subquotients \cite[Theorems 2.4 and 4.1]{Watanabe}. These assertions apply to finite permutations with no descents after position $n$, with $\frb=\frb_n$. Applying the tensor-filtration assertion twice gives
\[
 \operatorname{ch}M=\prod_h\Sch_{t_h}=\sum_s m_s\Sch_s,
\]
where $m_s$ are filtration multiplicities and every occurring $s$ has length $N$. The cyclic generator of $K_s$ has weight equal to the Lehmer code
\[
 \bigl(\#\{j>i:s(i)>s(j)\}\bigr)_{i=1}^n.
\]
A homomorphism to $\C_\rho$ is determined by the image of this generator and is zero unless its weight is $\rho$. The unique permutation with this code and no descents after $n$ is $w_0$, extended by fixed points. Moreover $K_{w_0}=\C_\rho$. Left exactness of $\Hom_{\frb}(-,\C_\rho)$ along the filtration therefore gives
\[
 \dim\Hom_{\frb}(M,\C_\rho)\le m_{w_0}.
\]
To identify this multiplicity, apply the longest divided difference $\partial_{w_0}$ on $n$ letters to the character identity. On homogeneous degree $N$ it computes integration in $H^*(\Fl_n)$, and on a length-$N$ Schubert polynomial it is $1$ for $s=w_0$ and $0$ otherwise. For the latter statement, each nonzero simple divided difference removes the prescribed right descent; after $N$ removals the permutation must be the identity, forcing $s=w_0$. Thus $m_{w_0}=c$. Together with \eqref{eq:hom-bound}, this proves $\rank C\le c$.

\subsection{The lower bound}
If $c=0$, the upper bound proves the proposition. Suppose $c>0$. By generic transversality, choose reference flags $H_1,H_2,H_3$ for which the intersection in \eqref{eq:c} consists of $c$ distinct transverse points, each in the prescribed relative cell. The cell boundaries have larger codimension and miss a general zero-dimensional intersection. We use standard flag geometry as in \cite{Brion,Purbhoo}.

After a common change of ambient basis, all these points lie in the lower-unitriangular chart; this is possible because finitely many nonempty open conditions on the ambient basis can be imposed simultaneously. Let $G_p$ be the lower-unitriangular frame of point $p$, and put $\pi_h=w_0t_h$. The simultaneous-basis description of the relative cell gives $X_h(p)\in B$ such that
\[
 H_{h,k}=\Span\{G_pX_h(p)e_i:\pi_h(i)\le k\}
 \qquad(1\le k\le n).
\]
Evaluate \eqref{eq:biform} at
\[
 X_h=X_h(p),\qquad Z_h=X_h(q)^{-1},
\]
and denote the resulting $c\times c$ evaluation matrix by $E$.

If $p\ne q$, then
\[
 \lambda_{pq}:\frn\longrightarrow\C,
 \qquad A\longmapsto\tr(G_q^{-1}G_pA)
\]
is nonzero: $G_q^{-1}G_p$ is lower unitriangular and is not the identity. The two bases adapted to $H_h$ show that
\[
 R_h=X_h(q)^{-1}G_q^{-1}G_pX_h(p)
 \quad\text{satisfies}\quad (R_h)_{ji}=0
 \ \text{if }\pi_h(j)>\pi_h(i).
\]
For $E_{ij}\in L_h$ we have $\pi_h(i)<\pi_h(j)$, and consequently
\[
 \lambda_{pq}\bigl(X_h(p)E_{ij}X_h(q)^{-1}\bigr)
     =\tr(R_hE_{ij})=(R_h)_{ji}=0.
\]
Thus a nonzero functional annihilates all columns of the evaluated map, and $E_{pq}=0$.

For $p=q$, identify the cotangent space in the $G_p$ frame with $\frn$ by the trace pairing against $\mathfrak{gl}_n/\frb$. In the $X_h(p)$ basis, the tangent to the relative cell is spanned modulo $\frb$ by the lower slots $(j,i)$ with $\pi_h(j)<\pi_h(i)$. Its annihilator is precisely $L_h$. Returning to the $G_p$ frame gives conormal space
\[
 X_h(p)L_hX_h(p)^{-1}.
\]
Transversality and the equality of total codimension with $N$ imply that the direct sum of these three conormal spaces maps isomorphically onto $\frn$. Hence $E_{pp}\ne0$.

The matrix $E$ is therefore diagonal with nonzero diagonal. On the other hand, \eqref{eq:biform} factors $E$ through $C$, by monomial evaluations in $X$ on the left and $Z$ on the right. Hence $c=\rank E\le\rank C$, completing the proof of Proposition~\ref{prop:rank}.

\section{Diagrams of filtered spaces}\label{sec:diagrams}
From this section onward, matrices act on the right of row vectors. At each space we fix a basis with integer weights in nondecreasing order, breaking ties once and for all. A matrix from a weighted space $U$ to a weighted space $V$ is \emph{filtered} if its $(i,j)$ entry is zero whenever the weight at source position $i$ exceeds the weight at target position $j$. Thus it preserves the subspaces spanned by weights at least any specified threshold. Composites of filtered maps are filtered, and an invertible filtered endomorphism has filtered inverse.

Let $Q$ be a finite directed graph. Assign weighted spaces $U_x,V_x$ to every vertex $x$. To an arrow $e:x\to y$ assign filtered matrices
\[
 A_e:U_x\longrightarrow U_y,\qquad B_e:V_x\longrightarrow V_y.
\]
Every allowed entry of every $A_e,B_e$ is an independent parameter. A \emph{map of diagrams} is a tuple of filtered matrices $D=(D_x)_x$, with $D_x:U_x\to V_x$, satisfying
\begin{equation}\label{eq:diagram}
 A_eD_y=D_xB_e\qquad(e:x\to y).
\end{equation}
A generic property means one holding on a nonempty Zariski open subset of the full affine space of arrow parameters. The question is whether the generic solution space of \eqref{eq:diagram} is nonzero.

\begin{lemma}\label{lem:reduction}
From $t_1,t_2,t_3$ satisfying \eqref{eq:c}, one can construct diagrams of polynomial size for which the generic space of maps is nonzero if and only if $\Delta\equiv0$.
\end{lemma}
\begin{proof}
Let $U,V$ have bases indexed by $1,\ldots,n$, of weights $2i$ and $2i-1$, respectively. A filtered map $U\to V$ is exactly a strictly upper triangular matrix. Introduce three terminal vertices $h=1,2,3$, each with pair $(U,V)$, and an incoming chain
\[
 (h,1)\longrightarrow(h,2)\longrightarrow\cdots
       \longrightarrow(h,n)\longrightarrow h.
\]
At its $k$th vertex use the coordinate subspaces, with inherited weights,
\[
 U_{h,k}=\Span\{e_i:t_h(i)\le k\},\qquad
 V_{h,k}=\Span\{e_j:t_h(j)<k\}.
\]
The arrows on each side of the chain are independently generic filtered maps.

On a nonempty open set, filtered basis changes turn every chain arrow into the displayed coordinate inclusion. To see this, require that every basis position already present have nonzero coefficient at that same position under the next arrow. At the first occurrence of a position choose its coordinate basis vector, and then propagate it through subsequent arrows. At each stage the propagated vectors, together with the newly introduced coordinate vector if any, form an upper triangular basis matrix with nonzero diagonal. This constructs the normalization at every vertex, including the terminal vertex. The conditions are nonempty because the coordinate inclusions themselves satisfy them.

After normalization, a terminal map $D_h$ extends to the chain if and only if
\[
 U_{h,k}D_h\subseteq V_{h,k}\quad\text{for all }k.
\]
Taking $k=t_h(i)$ imposes $t_h(j)<t_h(i)$ on every nonzero entry $(i,j)$. Along with filteredness, this is precisely $D_h\in L_h$. Conversely these inequalities imply every displayed containment. Since the normalized arrows are inclusions and $U_{h,n}=U$, the extension, when it exists, is unique.

Add one central vertex $b$ with pair $(U,V\oplus V)$ and three arrows $b\to h$. Write their source-side and target-side matrices as $X_h$ and $Y_h$. The $X_h$ are upper triangular. The changes just made used only chain parameters, so these new arrows still range independently over their full filtered spaces. In $V\oplus V$ order the two copies of each weight consecutively.

The combined map $(Y_1,Y_2):V\oplus V\to V\oplus V$ is generically a filtered isomorphism, as is seen by taking the two coordinate projections. A filtered basis change at the target-side central space makes $Y_1,Y_2$ these projections. The remaining independent arrow is then
\[
 Y_3=\begin{pmatrix}Z'_1\\Z'_2\end{pmatrix}
\]
with independent upper triangular blocks, where the block display groups the two copies of $V$. Equations \eqref{eq:diagram} become
\begin{equation}\label{eq:normalized}
 D_b=(X_1D_1,X_2D_2),\qquad
 X_1D_1Z'_1+X_2D_2Z'_2=X_3D_3.
\end{equation}

For clarity, the normalization relating this equation to \eqref{eq:split} is as follows. On the dense open set where $Z_3$ is invertible, multiply
\[
 X_1D_1Z_1+X_2D_2Z_2+X_3D_3Z_3=0
\]
on the right by $Z_3^{-1}$. Put $Z'_i=Z_iZ_3^{-1}$ for $i=1,2$, and then replace $D_3$ by $-D_3$. This gives the second equation of \eqref{eq:normalized}. The variables $Z'_1,Z'_2$ are independent general upper triangular matrices: the change $(Z_1,Z_2,Z_3)\leftrightarrow(Z'_1,Z'_2,Z_3)$ is invertible on this open set. No constraint on the $X_h$ is introduced.

Thus the generic kernels are identified. The chain maps and $D_b$ are uniquely determined by the terminal maps, so no additional nonzero solution can appear. The graph has $3n+4$ vertices and $3n+3$ arrows, and every space has dimension at most $2n$.
\end{proof}

\section{A stopping test for generic kernel existence}\label{sec:stop}
We now treat arbitrary explicitly listed diagrams as above, including repeated weights. Write $z\in\Q^M$ for the list of all arrow parameters, let
\[
 \HH=\bigoplus_x\Hom_{\mathrm{filt}}(U_x,V_x),\qquad q=\dim\HH,
\]
and write the equation pencil as
\[
 \Apencil(z):\HH\longrightarrow\bigoplus_{e:x\to y}\Hom(U_x,V_y),
 \qquad (\Apencil(z)D)_e=A_eD_y-D_xB_e.
\]
We may retain all matrix entries in the equation space. The entries of $\Apencil(z)$ are integer linear forms. If $q=0$, there is no nonzero map. Suppose henceforth $q>0$.

At each vertex use the full upper triangular groups for the chosen ordered bases of $U_x$ and $V_x$, including within equal-weight blocks. These groups are subgroups of the filtered automorphism groups and preserve every allowed arrow space. The tangent space to their orbit at $D\in\HH$ is
\begin{equation}\label{eq:tangent}
 \TT(D)=\{(-g_xD_x+D_xh_x)_x:g_x,h_x\text{ upper triangular}\}.
\end{equation}
Let $\varepsilon_j$ denote the $j$th coordinate vector in parameter space. The following criterion is computable by rational linear algebra.

\begin{lemma}\label{lem:stop}
Suppose $D\ne0$, $\Apencil(z)D=0$, and
\begin{equation}\label{eq:stop}
 \Apencil(\varepsilon_j)D\in\Apencil(z)\TT(D)\qquad(1\le j\le M).
\end{equation}
Then the generic equation matrix has a nonzero kernel.
\end{lemma}
\begin{proof}
Work over $\C$. The fixed-$D$ incidence slice
\[
 S_D=\{s:\Apencil(s)D=0\}
\]
is a linear space. Let $\mathcal B$ be the product of the triangular groups just specified. Consider the action map $S_D\times\mathcal B\to\C^M$ that sends the arrows at $s$ to
\[
 \bigl(G_x^{-1}A_e(s)G_y,\ H_x^{-1}B_e(s)H_y\bigr)_{e:x\to y}.
\]
Its image has the nonzero solution $(G_x^{-1}D_xH_x)_x$. This map stays in the given parameter space because all allowed arrow entries are independent and the triangular actions preserve the allowed spaces.

A group variation at $(z,I)$ induces an arbitrary $E\in\TT(D)$ and an arrow variation $b$ satisfying
\[
 \Apencil(b)D+\Apencil(z)E=0.
\]
Conversely, if an arrow direction $a$ satisfies this identity for some $E\in\TT(D)$, choose a group variation realizing $E$, and let $b$ be its arrow variation. Then $\Apencil(a-b)D=0$, so $a-b\in S_D$. Adding this slice direction realizes $a$ in the differential of the action map. Condition \eqref{eq:stop}, with the sign of $E$ chosen appropriately, therefore makes this differential surjective.

The source is smooth. Over $\C$ the submersion theorem gives an ordinary open subset of the parameter space in the image. Every full-column minor vanishes there, since the image has a nonzero kernel. Thus all these minors vanish identically. If the equation matrix has fewer than $q$ rows, generic singularity is automatic and the same conclusion holds.
\end{proof}

The criterion is sufficient at the particular pair $(z,D)$; we do not assume that a chosen kernel vector belongs to any preferred orbit. If $M=0$, the criterion is vacuous and correctly certifies the nonzero kernel.

\section{Rank improvement}\label{sec:improve}
Let $a_x=\dim U_x$ and $b_x=\dim V_x$. For a matrix $D_x$, a \emph{southwest rectangle} is the submatrix with rows $i,i+1,\ldots,a_x$ and columns $1,\ldots,j$, for some $1\le i\le a_x$, $1\le j\le b_x$. Define
\begin{equation}\label{eq:score}
 \Psi(D)=\sum_x\sum_{i=1}^{a_x}\sum_{j=1}^{b_x}
          \rank D_x[\{i,\ldots,a_x\},\{1,\ldots,j\}],
 \qquad L=\sum_xa_xb_x\min(a_x,b_x).
\end{equation}
Thus $0\le\Psi(D)\le L$. Left and right multiplication by invertible upper triangular matrices preserve each of these ranks: a suffix of rows is transformed among itself on the left, and a prefix of columns among itself on the right. Nonzero scalar multiplication also preserves $\Psi$.

\begin{lemma}\label{lem:orbit}
Let $P(t)\in\HH[t]$ with $P(0)\ne0$. If $P'(0)\notin\TT(P(0))$, then $\Psi(P(t))>\Psi(P(0))$ for generic $t$.
\end{lemma}
\begin{proof}
Each rectangle rank at generic $t$ is at least its value at zero, since a nonzero minor at zero stays a nonzero polynomial. We need only find one strict increase.

By constant upper triangular left and right operations, reduce each matrix $P_x(0)$ to a partial permutation matrix. An explicit elimination chooses the leftmost occupied column, takes its bottommost nonzero entry as pivot, scales it to $1$, and clears above it and to its right. Repeat on the remaining rows and columns. These are upper triangular operations, and they preserve the filtered zero pattern. The tangent condition and all rectangle ranks are invariant under these constant changes.

At a partial permutation matrix, the orbit tangent space is the coordinate span of the entries weakly above a pivot in its column or weakly to the right of a pivot in its row. Indeed the elementary left operations produce exactly the former entries, and the elementary right operations exactly the latter. Therefore the transformed derivative has a nonzero entry $(i,j)$ outside this set, at some vertex.

Consider its southwest rectangle with first row $i$ and last column $j$. It has no pivot in row $i$ and no pivot in column $j$. Let it contain $r$ pivots. Take all rows and columns of these pivots, together with row $i$ and column $j$, to form a square minor of order $r+1$. At zero the added row and column vanish, while the pivot block is a permutation matrix. The derivative of this minor is, up to sign, the nonzero $(i,j)$ derivative entry. Thus the minor is not identically zero and this rectangle has generic rank at least $r+1$, whereas its rank at zero is $r$.
\end{proof}

\begin{lemma}\label{lem:improve}
Suppose $D\ne0$, $\Apencil(z)D=0$, and \eqref{eq:stop} fails at $j$. Set $s=\rank\Apencil(z)$. Deterministically, using polynomially many rational linear algebra operations, one can either find a parameter point of rank greater than $s$, or find $z'=z+t\varepsilon_j$ and $D'\ne0$ with
\[
 \Apencil(z')D'=0,\qquad \rank\Apencil(z')=s,\qquad \Psi(D')>\Psi(D).
\]
In either case the update uses a positive integer $t\le1+q(L+2)$.
\end{lemma}
\begin{proof}
Write $\Apencil(t)=\Apencil(z+t\varepsilon_j)$. First test $t=1,\ldots,s+1$ for a rank greater than $s$. If one succeeds we have the first outcome. Suppose none does. Every $(s+1)$-minor has degree at most $s+1$ and vanishes at these $s+1$ points and at zero, hence identically. If no such minors exist the same rank bound is automatic. Since an $s$-minor is nonzero at zero, $\Apencil(t)$ has rank exactly $s$ over $\Q(t)$.

Choose row and column sets $I,J$ giving an invertible $s\times s$ submatrix at zero, and put
\[
 f(t)=\det\Apencil(t)_{I,J}.
\]
For $s=0$, take empty sets and $f=1$. Keep the coordinates of a vector $D(t)$ outside $J$ equal to those of $D$ and solve the equations on $I$ for its remaining coordinates. This gives a rational vector regular at zero with $D(0)=D$. The chosen rows span the full row space over $\Q(t)$, so $\Apencil(t)D(t)=0$ identically. Cramer's rule gives
\begin{equation}\label{eq:P}
 P(t):=f(t)D(t)\in\HH[t],\qquad \deg P\le s.
\end{equation}
Differentiating the kernel identity yields
\[
 \Apencil(0)D'(0)=-\Apencil(\varepsilon_j)D.
\]
Failure of \eqref{eq:stop} implies $D'(0)\notin\TT(D)$. Since $D\in\TT(D)$ by scalar multiplication and $f(0)\ne0$, we also have
\[
 P'(0)=f'(0)D+f(0)D'(0)\notin\TT(P(0)).
\]
Lemma~\ref{lem:orbit} now gives a generic strict score increase. In particular, the constant-rank branch cannot occur with $s=0$ and a failing stopping test.

We make the choice of $t$ explicit. In every southwest rectangle of $P(t)$ choose a minor witnessing its rank at zero, taking the empty minor if that rank is zero. At one improving rectangle replace this minor by a generically nonzero minor of order one larger. The sum of the orders of the chosen minors is at most $L+1$. Their product, multiplied by $f(t)$, is a nonzero polynomial of degree at most
\[
 s(L+1)+s=s(L+2).
\]
A nonzero univariate polynomial of degree at most $d$ cannot vanish at all $d+1$ distinct integers. Hence some
\begin{equation}\label{eq:grid}
 1\le t\le1+s(L+2)
\end{equation}
keeps $f(t)\ne0$, preserves every old rectangle rank, and increases one. It is enough for the algorithm to test $f(t)\ne0$ and $\Psi(P(t))>\Psi(D)$ over this grid; it need not construct the product used in the existence argument.

Set $z'=z+t\varepsilon_j$ and $D'=P(t)$. The pivot implies $\rank\Apencil(z')=s$. Moreover $D'\ne0$: some free coordinate of $D$ outside $J$ is nonzero, since otherwise the invertible pivot and the kernel equation would force $D=0$, and this coordinate is multiplied by the nonzero $f(t)$. This proves the second outcome and the stated bound.
\end{proof}

\begin{example}\label{ex:diagnostic}
The second outcome is necessary even for one arrow. Give every basis vector the same weight. Take $U_x=U_y=V_x=\Q$ and $V_y=\Q^2$, with $A_e=1$ and $B_e=(0,1)$. A map is $D_x=1$, $D_y=(0,1)$. Replacing $B_e$ by $(t,1)$ keeps the equation rank equal to $2$ and continues the map as $D_y(t)=(t,1)$. The first-column rectangle of $D_y$ has rank zero at $t=0$ and rank one for $t\ne0$. Its derivative is outside the triangular orbit tangent, which at $(0,1)$ only changes the second entry. Thus equation rank alone would not measure progress.
\end{example}

\section{The decision algorithm and its bit complexity}\label{sec:algorithm}

In a related setting, Baldoni, Vergne, and Walter \cite[Theorem~5.1]{BVW}
give a minimization formula for the generic Ext dimension associated with
filtration-preserving maps between quiver representations. Here the arrow
maps themselves preserve the filtrations, and we give a deterministic
polynomial-time test for whether the generic space of maps is nonzero,
using the southwest submatrix ranks to measure progress when the equation
rank does not increase.

\begin{proposition}\label{prop:algorithm}
For explicitly listed weighted spaces on a finite directed graph, with all allowed arrow entries independent, generic nonzero map existence is decidable in deterministic polynomial bit time.
\end{proposition}
\begin{proof}
Fix orders on all coordinates, pivots, and integers. If $q=0$, report that no nonzero map exists. Otherwise initialize $z=0$ and take any coordinate vector $D\in\HH$. Then $\Apencil(0)D=0$. Repeat the following operations.
\begin{enumerate}
\item Compute $s=\rank\Apencil(z)$. If $s=q$, report that the generic kernel is zero. At initialization or after a strict rank increase, if $s<q$, choose a nonzero kernel vector by elimination.
\item Test \eqref{eq:stop}. If it holds for every parameter coordinate, report that the generic kernel is nonzero.
\item Choose the first failing coordinate. Apply Lemma~\ref{lem:improve}. On a strict equation-rank increase, keep the new parameter point and return to step 1. Otherwise keep both the new point and the improved kernel vector and return to step 1.
\end{enumerate}
At a fixed equation rank, the score increases strictly and is at most $L$. When the equation rank increases, we may discard the old vector and score. Thus the lexicographic pair $(s,\Psi(D))$ increases at every update where a kernel remains, and there are at most
\[
 T=(q+1)(L+1)
\]
iterations. The full-column-rank test is a correct certificate of generic injectivity, and Lemma~\ref{lem:stop} proves the other stopping rule. Lemma~\ref{lem:improve} proves that the algorithm cannot become stuck.

It remains to bound bit lengths. Every parameter starts at zero and is changed at most $T$ times, by a positive integer at most $1+q(L+2)$. Thus
\begin{equation}\label{eq:param-bound}
 0\le z_j\le T\bigl(1+q(L+2)\bigr).
\end{equation}
The entries of $\Apencil(z)$ therefore have polynomial bit length throughout the algorithm, as do its minors of order at most $q$, by Hadamard's inequality.

At a rank restart, choose one free coordinate of a kernel vector to be $1$ and all other free coordinates to be $0$, solve using a nonsingular pivot, and multiply by its determinant. This gives a nonzero integer vector with polynomial bit length. Within a constant-rank stage, keep the integer vector $P(t)$ in \eqref{eq:P} without dividing by $f(t)$. Expanding the replaced column in Cramer's rule shows that every new coordinate is a sum of at most $q$ old coordinates multiplied by minors of order at most $q$ of the new equation matrix. A free coordinate is simply multiplied by $f(t)$. Consequently, if $B_D$ bounds the bit length of the old kernel coordinates, the new bound is
\[
 B_D+O\bigl(q(B_A+\log(q+1))+\log(q+1)\bigr),
\]
where $B_A$ bounds the bit length of entries of the equation matrices at the tested parameter values. This is additive growth by a polynomial, independent of $B_D$. There are only $T$ updates, so all kernel coordinates retain polynomial bit length.

To compute the continuation at any tested integer with $f(t)\ne0$, one can directly evaluate Cramer's formulas using the old free coordinates; symbolic expansion is unnecessary. Rectangle ranks, equation ranks, and determinants use exact rational or fraction-free elimination. For \eqref{eq:stop}, the generators in \eqref{eq:tangent} and their images have polynomial bit length, and membership is an ordinary span test. Standard exact elimination has polynomial bit complexity on such matrices. Both grids have polynomial size. Weight comparisons, including repeated weights, only determine allowed matrix positions and take polynomial time in the listed input size. This proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Check the length equality and the case $n=1$ as in Section~\ref{sec:det}. Otherwise construct the diagrams of Lemma~\ref{lem:reduction} and apply Proposition~\ref{prop:algorithm}. Report $c^w_{u,v}=0$ exactly when the generic map space is nonzero. Lemma~\ref{lem:reduction} and Proposition~\ref{prop:rank} prove this equivalence.

There are $3n+4$ vertices and $3n+3$ arrows, all spaces have dimension at most $2n$, and all weights have $O(\log(n+1))$ bits. In particular $q,M=O(n^3)$, the equation space has dimension $O(n^3)$, and $L=O(n^4)$. All stages of the decision procedure therefore take polynomial bit time in $n$, hence in the explicit permutation input length.
\end{proof}

\section{Diagnostics and scope}
For a small vanishing example, take $n=3$ and $t_1=t_2=t_3=213$. Every $L_h$ is spanned by $E_{12}$, and every column $X_hE_{12}Z_h$ has zero second row. Thus $\Delta=0$. If instead $t_3=132$, the first two columns can be chosen as $E_{12}$ and $E_{12}+E_{13}$, and the third as $E_{23}$. Their determinant is nonzero. These examples check the inversion and triangular-action conventions directly.

The separately reported independent modular audit agreed with divided differences for all $1{,}153$ ordered length-balanced top triples in $S_2,S_3,S_4$, using arithmetic modulo $1009$ and starting at the zero arrow assignment. The enumeration used no symmetry or descent filters. This is a finite implementation check and is not used in the proof. Example~\ref{ex:diagnostic} isolates the constant-equation-rank branch without Schubert calculus.

The theorem concerns vanishing of ordinary complete-flag structure constants in type A. The coefficient-matrix identity is exact, but the algorithm does not compute a positive coefficient from the implicit matrix.

\end{document}